\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the ninety-ninth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\Fp}{\mathbf F_p}
\newcommand{\Fr}{\mathbf F_r}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\Rset}{\mathcal R_p}
\newcommand{\Jset}{\mathcal J}
\newcommand{\calG}{\mathcal G}
\newcommand{\calN}{\mathcal N}

\newcommand{\wh}{\widehat}

\newcommand{\ol}{\overline}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Gal}{Gal}

\newcommand{\Hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\title[CGI 99 --- Primitive prime divisors and multiplicity]{CGI 99 --- Primitive Prime Divisors of \(a^N-b^N\)\\
with Multiplicity Coprime to a Chosen Prime \(p\mid N\)}
\hypersetup{pdftitle={CGI 99 — Primitive Prime Divisors of a\string^N − b\string^N with Multiplicity Coprime to a Chosen Prime p Dividing N}}
\subjclass[2020]{Primary 11A41, 11D41. Secondary 11R18, 11R37, 11T24}
\keywords{Primitive divisor, multiplicity, cyclotomic value, Hilbert symbol, finite Fourier transform, Kummer extension}
\begin{document}
\begin{abstract}
Let $p$ be prime and suppose that the ratio of two coprime integers
has order $r$ or $2r$ modulo $p$, where $r$ is an odd prime.
We give families of indices $N$ divisible by $p$ for which
$a^N-b^N$ has a primitive prime divisor of multiplicity coprime to $p$.
The result holds for every odd prime $r\le23$, and for
$r=2q+1$ with $q$ an odd prime and $p$ a primitive root modulo $q$.
The indices include $2^e p^f rL$ with $e\ge0$, $f\ge1$ and arbitrarily
many prime factors of $L$ in specified residue classes.
One set of classes works for all these orders at a fixed $p$.
Its relative size is $1-O_\eta(p^{-1/2+\eta})$ for every $\eta>0$.
We combine Hilbert reciprocity, integer matrices and a finite Fourier
test with two independent computations. For any $k$ distinct indices
in the family, adjoining the $p^t$-th roots of the differences
to the $p^t$-th cyclotomic field gives an extension of degree $p^{tk}$.
\end{abstract}
\maketitle

\section{First occurrence and multiplicity}

\subsection*{A first occurrence with multiplicity one or seven}
The prime \(337\) first divides \(2^N-1\) at \(N=21\), with
multiplicity one. Keep \(N=21\) and put \(B_h=2^{337^h}\).
Since \(337\) is coprime to \(3\) and \(21\), the orders of \(B_h\)
modulo \(7\) and \(337\) remain \(3\) and \(21\), respectively.
Yet the multiplicity of \(337\) changes. In fact,
\[
 v_{337}(B_h^{21}-1)
   =v_{337}(2^{21}-1)+h=1+h .
\]
Each step raises a number congruent to \(1\) modulo \(337\) to
the power \(337\), increasing the valuation of its difference from
\(1\) by one by the binomial theorem. At \(h=6\) the multiplicity
is exactly seven. Theorem~\ref{main} then guarantees a \emph{different}
prime appearing for the first time at \(21\) whose multiplicity
is coprime to seven.

\subsection*{Independent choices of roots}
Return to base two. Set \(A=2^{21}-1\) and \(B=2^{42}-1\).
The prime \(5419\) first appears at \(42\).
The two valuation rows below determine how the roots of \(A\)
and \(B\) can move under field automorphisms.
\[
\begin{array}{@{}lcc@{}}
\toprule & A & B\\ \midrule
 v_{337} & 1 & 1\\
 v_{5419}& 0 & 1\\ \bottomrule
\end{array}
\qquad\qquad
\begin{array}{@{}rr@{}}
\toprule m & \text{Automorphisms over }\Q(\zeta_m)\\ \midrule
 7 & 49\\ 49 & 2{,}401\\343 & 117{,}649\\ \bottomrule
\end{array}
\]
For each indicated \(m\) we adjoin \(A^{1/m}\) and \(B^{1/m}\)
to \(\Q(\zeta_m)\), where \(\zeta_m\) is a primitive \(m\)th root of
unity. Theorem~\ref{kummerfinite} shows that all \(m^2\) choices of
the two images occur independently.

For the homogeneous cyclotomic polynomial
\(\Phi_N(a,b)=b^{\varphi(N)}\Phi_N(a/b)\), we have
\[
 \Phi_{21}(1,2)=7\cdot337,\qquad
 \Phi_{42}(1,2)=5419 .
\]
The prime \(7\) already appeared at \(3\). Its single occurrence
in the first value alone rules out a seventh power, without
saying anything about the multiplicities of the new primes.

For nonzero coprime integers \(a,b\) with \(\abs{a}\ne\abs{b}\),
call a prime \(l\) \emph{primitive at \(N\)} if it divides
\(a^N-b^N\) and divides none of \(a^i-b^i\) for \(1\le i<N\).
Equivalently, \(l\nmid ab\) and \(\ord_l(b/a)=N\).
Write \(v_l\) for the valuation with \(v_l(l)=1\).
Our conclusion for a prime \(p\mid N\) is
\begin{equation}\label{goal}
 \text{there is a prime }l\text{ with }\quad
 \ord_l(b/a)=N,\qquad p\nmid v_l(a^N-b^N).
\end{equation}
The prime \(l\) is \(1\bmod N\). Its multiplicity in \(\Phi_N(a,b)\)
equals that in \eqref{goal}.

For each prime \(p\ge7\) let \(\Rset\) consist of the odd prime
divisors \(r\) of \(p-1\) that satisfy at least one of the following
conditions.
\begin{enumerate}
\item \(r\le23\).
\item \(r=2q+1\) for an odd prime \(q\), and \(\ord_q p=q-1\).
\end{enumerate}
The second condition applies for infinitely many \(p\) for each
such fixed pair \(q,r\), by the Chinese remainder theorem and
Dirichlet's theorem. We make no assumption on how many pairs \(q,r\)
exist.

\begin{thm}\label{main}
Let \(p\ge7\) be prime, \(r\in\Rset\), and put
\[
 h=\gcd(p-1,r-1),\qquad M=(p-1)/h.
\]
Let \(a,b\) be nonzero coprime integers with \(p\nmid ab\) and
\(\ord_p(b/a)\in\{r,2r\}\). Take
\begin{equation}\label{family}
 N=2^e p^f r L,\qquad e\ge0,\quad f\ge1,\quad L\ge1,\quad
 \gcd(L,2pr)=1 .
\end{equation}
Then \eqref{goal} holds if each prime \(s\mid L\) satisfies
\begin{equation}\label{generator}
                 \ord_p(s^{r-1})=M .
\end{equation}
In particular \(L=1\) is allowed. Every prime that generates
\(\Fp^\times\) satisfies \eqref{generator}.
\end{thm}

\begin{thm}\label{density}
For each prime \(p\ge7\) there is an explicitly constructible set
\(\calG_p\subseteq\Fp^\times\) containing all generators, with
\begin{equation}\label{ratio}
 \delta_p=\frac{\#\calG_p}{p-1}
          =1-O_\eta(p^{-1/2+\eta})\qquad(\eta>0).
\end{equation}
For every \(r\in\Rset\) and every pair of bases in Theorem~\ref{main},
conclusion \eqref{goal} holds throughout \eqref{family} if
\(s\bmod p\in\calG_p\) for every prime \(s\mid L\).
For fixed \(p,r\), the set \(\calN_{p,r}\) of indices so obtained satisfies
\begin{equation}\label{count}
 \#\{N\in\calN_{p,r}:N\le x\}
           \asymp_{p,r} x(\log x)^{\delta_p-1}\qquad (x\to\infty).
\end{equation}
The classes of the numbers \(a^N-b^N\), \(N\in\calN_{p,r}\), are
linearly independent over \(\Fp\) in \(\Q^\times/(\Q^\times)^p\).
The same assertion holds for the family of cyclotomic values
\(\Phi_N(a,b)\).
\end{thm}

For instance, at \(p=7\) the only order \(r\in\Rset\) is \(3\).
All four classes \(2,3,4,5\bmod7\) work simultaneously.
Thus both \(21L\) and \(42L\) are covered for every \(L\) coprime to
\(42\) supported on these classes. Equation~\eqref{ratio} concerns
the primes used to form \(L\). Equation~\eqref{count} counts
integers at a fixed \(p\).

\subsection{Comparison with earlier results}
The classical primitive divisor theorem and the cyclotomic proof
of Birkhoff and Vandiver \cite{bv} address first occurrence.
The multiplicity question has several forms. Pineda Montoya
\cite{pm} studies primitive primes of multiplicity at most two
under additional height and local estimates, and simple primitive
primes under radical estimates. Here the multiplicity can be large.
We exclude all multiples of the selected prime \(p\) at the expense
of conditions on the index and the residue order of the bases.

For a prime index, Bartolom\'e and Mih\u{a}ilescu \cite{bm} and
Liu \cite{liu} study perfect powers in the homogeneous quotient
\((A^p+B^p)/(A+B)\), allowing a factor \(p\). To see the distinction,
take \(A=a^r,\ B=b^r\). Then
\begin{equation}\label{quot}
 \frac{a^{rp}+b^{rp}}{a^r+b^r}
       =\Phi_{2p}(a,b)\Phi_{2rp}(a,b).
\end{equation}
A prime detected in the first factor need not have order \(2rp\).
At the odd index, when \(\ord_p(b/a)=r\), we obtain a prime
of order \(rp\) even after removal of the factor \(p\) from
\(\Phi_{rp}(a,b)\). The arguments below use neither a perfect-power
theorem for a prime index nor a height comparison.

The local derivatives in the proof belong to the classical
Kummer--Mirimanoff method. See Agoh and Mori \cite{am} for systems
of congruences and Angl\`es \cite{ang} for the relation between
cyclotomic units, norm-residue symbols and Mirimanoff polynomials.
Here we keep the individual places above \(p\) until after taking
a Hilbert pairing. The resulting shifts on \(\Fr\) detect the
individual factor in \eqref{quot}. Additional primes of the index
act by commuting dilations. Counting the weights on which these
dilations are invertible gives the common set in Theorem~\ref{density}.

\section{One cyclotomic factor at a time}\label{normsec}

\subsection{Powers of the index}
Suppose \(\rad(m)\mid n\), where \(\rad(m)\) is the product of
the distinct prime divisors of \(m\). If \(b^m/a^m\) has order \(n\)
modulo \(l\), the order \(w\) of \(b/a\) satisfies
\(w/\gcd(w,m)=n\). Comparing valuations at the primes dividing \(m\)
gives \(w=mn\). The valuation of
\((a^m)^n-(b^m)^n\) is the one needed at \(mn\).

For \eqref{family}, set \(n=\rad(N)\) and \(m=N/n\).
Then \(r\nmid m\), so the order of \(b^m/a^m\bmod p\) is \(r\) or \(2r\).
For any odd \(d>1\), negating a residue of order \(d\) gives order
\(2d\) in odd characteristic, and conversely. The multiplicity
in a difference of exponent \(2d\) at a primitive prime is that in
the sum of exponent \(d\), since the two factors are coprime there.
Thus replacing a base by its negative interchanges the two assertions
at \(d,2d\). It suffices to consider
\begin{equation}\label{core}
 t=b/a\bmod p,\quad \ord_p t=r,\quad L\text{ squarefree},\qquad
 n_\epsilon=\begin{cases}
 rpL&(\epsilon=1),\\
 2rpL&(\epsilon=-1).
 \end{cases}
\end{equation}
The same reduction proves a useful extension. For any \(N\) with
\(\rad(N)=n_\epsilon\), the residue-order hypothesis can be imposed
on \((b/a)^{N/\rad(N)}\). For example, an initial order
\(r^c\) or \(2r^c\) allows the factor \(r\) in \eqref{family} to be
replaced by \(r^c\).

\subsection{Norm and support}
For the present section assume that no prime \(s\mid L\)
is \(1\bmod {rp}\). Both conditions on auxiliary primes used below
will have this property. Define
\[
 P_L(X)=\prod_{d\mid L}(1-X^d)^{\mu(L/d)}
   =\begin{cases}1-X&(L=1),\\ \Phi_L(X,1)&(L>1).\end{cases}
\]
Use primitive complex roots of unity \(\xi=\zeta_r,\ \zeta=\zeta_p\).
Put \(K=\Q(\xi,\zeta)\), \(H=\Fr^\times\), and set
\begin{align}
 A_i&=a^{\varphi(L)}P_L\big(\epsilon(b/a)\xi^i\zeta\big)
                    &&(i\in H),\label{Ai}\\
 U_i&=P_L(\epsilon\xi^i\zeta)
                    &&(i\in\Fr).\label{Ui}
\end{align}
In particular \(U_0\) is available. We impose no power condition on
the analogous \(A_0\).

\begin{lem}\label{support}
If \eqref{goal} fails at \(n_\epsilon\), the valuation of each \(A_i\)
at every finite place of \(K\) away from \(p\) is a multiple of \(p\).
All \(U_i\) and \(1+\zeta\) are units away from \(p\).
\end{lem}

\begin{proof}
Let \(\sigma_u\) fix \(\xi\) and take \(\zeta\) to \(\zeta^u\).
Multiplying the linear factors with primitive \(L\)-th roots gives
\[
 \prod_{i\in H}\prod_{u\in\Fp^\times}\sigma_u A_i
                =\Phi_{n_\epsilon}(a,b).
\]
Indeed the products of the three roots have exact order \(rpL\),
and the minus sign changes it to \(2rpL\). These products are
distinct and exhaust the corresponding primitive roots.

A prime \(l\) of this value is coprime to \(ab\). For the squarefree
index \(n_\epsilon\), reduction of the cyclotomic polynomial gives
\[
 \ord_l(b/a)=
 \begin{cases}
 n_\epsilon& l\nmid n_\epsilon,\\
 n_\epsilon/l& l\mid n_\epsilon .
 \end{cases}
\]
For the second line reduce
\(\Phi_{ld}(X,1)=\Phi_d(X^l,1)/\Phi_d(X,1)\) with \(l\nmid d\).
If \(l\mid n_\epsilon\) and \(l\ne p\), then \(p\mid l-1\),
excluding \(2,r\). If \(l\mid L\), we also have \(r\mid l-1\),
contrary to the assumption on \(L\).
Away from \(p\), the value therefore has only primitive divisors.
At such a prime all roots retain their orders and remain distinct.
At a place over \(l\) at most one factor in the displayed product
can have positive valuation, as one sees after adjoining the
\(L\)-th roots. The valuation of that factor is a multiple of \(p\)
under the supposition of the lemma.

Finally, up to roots of unity the factors of \(U_i\) over the larger
field are \(1-\rho\). The order of \(\rho\) is \(p\) times a number
coprime to \(p\). Such a factor is a unit unless the order is \(p\),
when it is a unit away from \(p\). This follows by evaluating the
cyclotomic polynomial at \(1\). The same argument applies to
\(1+\zeta\).
\end{proof}

When \(L=1\), \(v_p(\Phi_{rp}(a,b))=1\). Indeed \(p\mid a^r-b^r\),
\(p\nmid a-b\), and the binomial expansion gives
\(v_p(a^{rp}-b^{rp})=1+v_p(a^r-b^r)\).
The \(p\)-part in the factorization of the difference lies in
\(\Phi_r\) and \(\Phi_{rp}\), since \(p\nmid a^p-b^p\).
The order \(r\) also gives \(p\nmid\Phi_{2rp}(a,b)\).

\section{Local coordinates and the line sums}\label{localsec}

\subsection{A coordinate at the uniformizer}
The places of \(K\) above \(p\) are indexed by \(z\in H\) through
\(\xi\equiv t^z\). All completions identify with
\(E=\Q_p(\zeta)\) by maps fixing \(\zeta\).
Write \(\pi=\zeta-1\), \(\mathcal O=\Z_p[\zeta]\).
For \(2\le m\le p-2\) we use an additive coordinate \(\lambda_m\)
on \(E^\times/(E^\times)^p\). On a unit, reduce modulo \(p\) and
substitute \(\zeta=\exp T\) in
\[
 \mathcal O/p\mathcal O\simeq\Fp[\pi]/(\pi^{p-1})
                  \simeq\Fp[T]/(T^{p-1}).
\]
Divide the resulting series by its constant term and take \(m!\)
times the coefficient of \(T^m\) in its formal logarithm.
All logarithms of series with nonzero constant term below use this
normalization. Extend by additivity, prescribing
\begin{equation}\label{pi}
 \lambda_m(\pi)=m![T^m]\log\frac{\exp T-1}{T}.
\end{equation}
The right side uses the exponential through degree at most \(p-1\).
The definition kills \(p\)-th powers. For \(1\le u<p\) it satisfies
\begin{equation}\label{equiv}
 \lambda_m(\sigma_u w)=u^m\lambda_m(w)\qquad(w\in E^\times).
\end{equation}
For units this is the substitution \(T\mapsto uT\).
For \(\pi\), the ratio \(\sigma_u\pi/\pi\) is a unit and its
logarithm after normalization is the difference of the two series
in \eqref{pi} at \(uT\) and \(T\).

\begin{lem}\label{pair}
Suppose \(x,y\in K^\times\) have valuations in \(p\Z\) at every
finite place away from \(p\). Write \(x_z,y_z\) for their images in \(E\).
If \(2\le j,k\le p-2\) and \(j+k=p\), then
\begin{equation}\label{recip}
             \sum_{z\in H}\lambda_j(x_z)\lambda_k(y_z)=0 .
\end{equation}
\end{lem}

\begin{proof}
We use nondegeneracy of the local \(p\)-th Hilbert symbol,
its triviality on two units away from \(p\), and the product law
\cite[III, Theorem 4.4 and VIII, \S5, (5.8)--(5.10)]{milne}.
Let \(\Delta=\Gal(K/\Q(\xi))\), and in the group algebra over
\(\Fp\) write
\[
             e_m=\frac{1}{p-1}\sum_{u\in\Fp^\times}u^{-m}\sigma_u .
\]
The \(m\)-eigenspace of the local multiplicative group modulo
\(p\)-th powers is one-dimensional for \(2\le m\le p-2\).
In detail, the valuation contributes weight zero, residue units
give nothing and \(1+\pi\mathcal O=\mu_p(1+\pi^2\mathcal O)\)
is a direct product. The roots of unity here have weight one.
The \(p\)-adic logarithm identifies the second factor modulo
\(p\)-th powers with \(\pi^2\mathcal O/p\pi^2\mathcal O\).
Its successive layers have weights \(2,3,\ldots,p\), once each
before reduction modulo \(p-1\). The action is semisimple since
\(p\nmid\#\Delta\). The value \(m!\) on \(1+\pi^m\) and
\eqref{equiv} show that \(\lambda_m\) is a coordinate on the stated
line and is unchanged by \(e_m\).

The target \(\mu_p\) of the pairing has weight one. Thus the two
lines of weights \(j,k\) pair perfectly. In the exponent of \(\zeta\)
the pairing of \(e_j x_z\) and \(e_k y_z\) is a fixed nonzero
multiple of \(\lambda_j(x_z)\lambda_k(y_z)\). The same multiple
works at every \(z\) because the identifications fix \(\zeta\) and
intertwine \(\Delta\). Use the product law on the global classes
\(e_j x,e_k y\). The valuation hypothesis survives projection.
At finite places away from \(p\) both classes have unit representatives,
and all infinite places are complex. This leaves \eqref{recip}.
\end{proof}

\subsection{The effect of another prime in the index}
Define on \(\Fr\) the functions
\begin{equation}\label{f}
 f_m(v)=m![T^m]\begin{cases}
 \log(1-\epsilon t^v\exp T),&\epsilon t^v\ne1,\\[2pt]
 \log((\exp T-1)/T),&\epsilon t^v=1 .
 \end{cases}
\end{equation}
Here and below the sign and \(t\) in \eqref{core} are fixed.
For \(r\nmid s\) write \(D_s W(v)=W(sv)\). Put
\begin{equation}\label{dilation}
 H_m=\prod_{s\mid L,\ s\ {\rm prime}}(s^m D_s-I)f_m
    =\sum_{d\mid L}\mu(L/d)d^m D_df_m .
\end{equation}
Both \(f_m\) and \(H_m\) have parity \((-1)^m\).
Indeed inversion of the argument in \eqref{f} changes \(T\)
to \(-T\) up to a linear term in the logarithm. The regularized
value has the same parity in degrees \(m\ge2\).

\begin{lem}\label{values}
The images of \eqref{Ai} and \eqref{Ui} at the place \(z\) have
coordinates
\[
        \lambda_m((A_i)_z)=H_m(1+iz),\qquad
        \lambda_m((U_i)_z)=H_m(iz).
\]
For \(A_i\) exclude \(m=p-2\) if \(\epsilon=1\) and \(L=1\).
\end{lem}
\begin{proof}
At an argument \(\epsilon t^v\ne1\) the same holds after raising
to any power \(d\mid L\), since \(d\) is odd and coprime to \(r\).
The logarithm of the product defining \(P_L\) gives \eqref{dilation}
term by term. The scalar \(a^{\varphi(L)}\) has zero coordinate.

If the argument equals one and \(L>1\), the polynomial \(P_L\)
is a unit at \(1\bmod p\), since \(P_L(1)\) is \(1\) or a prime of \(L\).
Substitute \(\exp T\) into the polynomial. The powers of \(T\) in
the separate factors cancel since \(\sum_{d\mid L}\mu(L/d)=0\).
The remaining normalized factors are
\((\exp(dT)-1)/(dT)\). This also works at \(m=p-2\).

For \(L=1\) the exceptional auxiliary element is \(1-\zeta\),
handled by \eqref{pi}. At an exceptional \(A_i\) the image of
\((b/a)\xi^i\) is \(1+cp\), \(c\in\Z_p\). The quotient
\[
 \frac{1-(1+cp)\zeta}{1-\zeta}=1+\frac{cp\zeta}{\pi}
                  \in 1+\pi^{p-2}\mathcal O
\]
leaves every coordinate through \(p-3\) unchanged.
It can change the coordinate at \(p-2\), since
\(p/\pi\equiv-\pi^{p-2}\pmod{\pi^{p-1}}\).
\end{proof}

\subsection{Nine centers}
Take an odd \(j\) with \(3\le j\le p-4\) and let \(k=p-j\).
When \(L>1\) we may also use \(j=p-2\).
Set \(F=H_j\), \(G=H_k\), so \(F\) is odd and \(G\) is even.
Suppose \eqref{goal} fails. Lemmas~\ref{support}--\ref{values}
applied to the pairs \((A_1,U_0),(A_1,U_d),(U_d,A_1),(A_1,A_d)\)
give, for \(d\in H\),
\begin{align}
 F(1)G(0)&=0,\label{zero}\\
 \sum_{z\in H}F(1+z)G(dz)&=0,\qquad
 \sum_{z\in H}F(dz)G(1+z)=0,\label{two}\\
 \sum_{z\in H}F(1+z)G(1+dz)&=0.\label{two2}
\end{align}
Here \(\sum_{z\in H}F(1+z)=-F(1)\).
Sum the first identity of \eqref{two} and \eqref{two2} separately
over \(d\). Subtracting gives \(F(1)(G(1)-G(0))=0\), so
\(F(1)G(1)=0\). We can now insert \(z=0\) in all three sums.
The unshifted sum vanishes by parity. Changing signs of the
arguments independently and varying the slope gives
\begin{equation}\label{line}
 \sum_{z\in\Fr}F(z+u)G(dz+v)=0
       \quad(d\in H,\ u,v\in\{0,1,-1\}).
\end{equation}
In the next two sections we find a weight for which \(F\ne0\)
and \(G\) is nonconstant, then exclude such a pair in \eqref{line}.
The order \(3\) uses only a scalar pairing.

\section{Enough complementary weights}\label{weights}

Write \(g=(p-1)/2\), \(d=(p-1)/r\). Thus \(d\) is even.
A weight \(m\) is usable for a prime \(s\mid L\) when
\begin{equation}\label{usable}
                    s^{m(r-1)}\ne1\pmod p.
\end{equation}
Indeed \(D_s^{r-1}=I\), so \(s^mD_s-I\) is invertible under this
condition. It also induces an isomorphism modulo the constant
functions. Under \eqref{generator} condition \eqref{usable} is
simply \(M\nmid m\).

For \(r\ge5\) let \(\Jset_\epsilon\) be the set of odd \(j\)
with \(3\le j\le p-4\) such that, for \(k=p-j\),
\begin{equation}\label{good}
 f_j\ne0,\quad f_k\ \text{is nonconstant},\qquad
                    M\nmid j,\quad M\nmid k.
\end{equation}
The set depends only on \(p,r,\epsilon\). Replacing \(t\) by another
generator of the group of order \(r\) permutes the arguments.

\begin{prop}\label{many}
For \(r\ge5\),
\[
            \#\Jset_\epsilon\ \ge\
           g\log_p(p/d)-h-1>0 .
\]
In particular the cardinality is \(\gg p/\log p\) uniformly
as \(p\to\infty\).
\end{prop}

\subsection{Two integer matrices}
For \(m\ge1\) with \(m\le p-3\), put
\[
 S_c(m)=\sum_{\substack{1\le a\le p-1\\a\equiv c\bmod r}}
                         \epsilon^a a^m\pmod p \qquad(c\in\Fr).
\]
Expanding the first logarithmic derivative by a finite geometric
sum, then differentiating \(m\) times, gives
\begin{equation}\label{finite}
 (1-\epsilon z) f_{m+1}(v)
             =-\sum_{c\in\Fr}S_c(m)z^c,\qquad z=t^v .
\end{equation}
At a regular argument this follows since the positive derivatives
of \(\exp(pT)\) in the required range are zero modulo \(p\).
At the pole \(z=\epsilon=1\) both sides vanish because
\(\sum_{a=1}^{p-1}a^m=0\bmod p\).
Interpolation at the \(r\) distinct roots shows that
\(f_{m+1}=0\) forces every \(S_c(m)\) to vanish. Constancy forces
\(S_c(m)=0\) for \(c\notin\{0,1\}\). These implications suffice.

For \(\nu\in\{1,-1\}\) form integer rows indexed by \(1\le a\le g\),
\begin{equation}\label{shortrow}
 w_c^\nu(a)=\epsilon^a
       \big([a\equiv c\bmod r]+\nu\epsilon[a\equiv1-c\bmod r]\big).
\end{equation}
Use every \(c\) for \(\nu=1\), and omit \(0,1\) for \(\nu=-1\).
For \(2c=1\) divide the row by two if nonzero.
Discard zero rows. Extend each row by \(w(-a)=\nu w(a)\)
on \(\Fp^\times\), then include all its multiplicative translates
\(w(ua)\) restricted to \(1\le a\le g\). Call the resulting
matrices \(W_\nu\).
Every row has squared Euclidean norm at most \(d\).
In fact the pair of residue classes has \(2d\) elements on the full
range before folding \(a\) against \(p-a\), and a self-paired
class has \(d\). Translation is a signed permutation.

For \((-1)^m=\nu\) the dot product with \(v_m=(a^m)_{a=1}^g\)
gives \(S_c(m)\), up to the stated division and a factor \(u^{-m}\)
on translation. This follows from \(p\equiv1\bmod r\) and
\(\epsilon^{p-a}=\epsilon\epsilon^a\).
For either parity the \(g\) vectors \(v_m\), \(0\le m\le p-2\)
of that parity, are a basis over \(\Fp\). This is the Vandermonde
determinant in the distinct squares \(1^2,\ldots,g^2\).

\begin{lem}\label{rank}
Over \(\C\), \(W_{-1}\) has rank \(g\) for \(r\ge5\).
For \(r\ge3\) the rank of \(W_1\) is \(g\) when \(\epsilon=1\)
and \(g-1\) when \(\epsilon=-1\).
\end{lem}

\begin{proof}
Translation invariance reduces the calculation to characters
\(\chi\bmod p\) with \(\chi(-1)=\nu\), restricted to the half range.
The principal character contributes to \(W_1\) exactly for
\(\epsilon=1\). For \(\epsilon=-1\) the signs on every residue class
alternate for \(d\) terms.

Suppose a nonprincipal \(\chi\) annihilates all the rows of its
parity, with the ordinary bilinear pairing. Define
\[
 B_\chi(X)=\frac{\sum_{a=1}^{p-1}\chi(a)X^a}{1-X^p}.
\]
Let \(\omega\) be a primitive complex \(r\)-th root.
The values \(B_\chi(\epsilon\omega^s)\), \(s\in H\), are constant.
For \(\nu=1\) the numerator is zero by folding. For \(\nu=-1\)
only the residue sums at \(0,1\) can survive, and reflection makes
the numerator a multiple of \(1-\epsilon\omega^s\).
The denominator equals \(1-\epsilon\omega^s\) in either case.

Choose a nonprincipal character \(\psi\bmod r\) with
\(\psi(-1)=-\nu\). Such an odd character exists for \(r\ge3\)
and such a nonprincipal even character for \(r\ge5\).
Multiply by \(\ol\psi(s)\) and sum over \(s\in H\).
Using the power series at \(\epsilon x\omega^s\), \(x\uparrow1\),
we obtain
\begin{equation}\label{abel}
 0=\tau(\ol\psi)L(0,\chi\psi)
 \begin{cases}
  1,&\epsilon=1,\\
  2\chi(2)\psi(2)-1,&\epsilon=-1 .
 \end{cases}
\end{equation}
Here \(\tau(\ol\psi)=\sum_{s\in H}\ol\psi(s)\omega^s\).
Indeed \(B_\chi(X)=\sum_{a\ge1}\chi(a)X^a\) in the open disk.
Summation first over \(s\) introduces \(\tau(\ol\psi)\psi(a)\),
and the alternating case counts twice the even terms minus all
terms. For a nonprincipal periodic character \(\kappa\) of conductor
\(c\), the radial limit at one is
\(-c^{-1}\sum_{a=1}^c a\kappa(a)=L(0,\kappa)\).
The character \(\chi\psi\) is primitive and odd, so this last value
is nonzero by the functional equation and Dirichlet nonvanishing
at one \cite[Ch.~4]{wash}. The other factors in \eqref{abel}
are nonzero as well. This contradiction proves the rank assertions.
\end{proof}

\subsection{Counting the losses}
If an integer matrix of rational rank \(R\) has rank at most
\(R-z\) modulo \(p\), every \(R\)-rowed minor is divisible by \(p^z\).
This follows by integer row and column reduction. A nonzero minor
of rows of squared norm at most \(d\) therefore yields
\begin{equation}\label{vol}
                         p^{2z}\le d^R
\end{equation}
by Hadamard's inequality.

\begin{proof}[Proof of Proposition~\ref{many}]
An odd \(j\) with \(f_j=0\) gives a kernel column \(v_{j-1}\) for
\(W_1\) modulo \(p\). If \(\epsilon=-1\), \(v_0\) is an additional
kernel column and accounts for the one missing rational dimension.
An even \(k\) with \(f_k\) constant gives a kernel column \(v_{k-1}\)
for \(W_{-1}\). By the basis property, Lemma~\ref{rank} and
\eqref{vol}, the two losses together are at most \(g\log_p d\).
Of the \(g-2\) pairs before these losses, at most \(h-1\) meet a
multiple of \(M\), since the list of such multiples between \(2\)
and \(p-2\) has at most \(h-1\) entries. This proves the lower bound.

To see positivity, \(h=\gcd(d,r-1)\le\min(d,r-1)\).
For \(2\le d\le r-1\) one has \(p<r^2\), so
\(g\log_p r>rd/4\ge d+1\) except at \(r=5,d=2\).
There \(5^5>11^3\) suffices. For \(d\ge r-1\) use that
\(d/\log(rd+1)\) is increasing, and the bound at \(d=r-1\).
Finally \(p/d>r\) and \(h\le\sqrt{p-1}\), giving the uniform
asymptotic assertion.
\end{proof}

\subsection{Order three}
For \(r=3\) we pair \(A_1\) directly with \(1+\zeta\).
Let \(b_k=k![T^k]\log(1+\exp T)\). A contradiction follows from
\(H_j(1)b_{p-j}\ne0\), by Lemma~\ref{pair} and oddness.
On \(\mathbf F_3\) a nonzero odd function is nonzero at \(1\).

\begin{lem}\label{three}
At \(r=3\) one can replace the condition on \(f_k\) in
\eqref{good} by \(b_k\ne0\). For \(p\ge13\) the resulting set
is nonempty and has size \(\gg p/\log p\) as \(p\to\infty\).
For \(p=7\) use \(j=5\) when \(L>1\), and \(j=3\) when \(L=1\).
\end{lem}
\begin{proof}
The first matrix still applies. For the second use all translates
of \(w(a)=(-1)^{a-1}\) with odd extension. Its dot product with
\(v_{k-1}\) is \(b_k\) by \eqref{finite} with sign \(-1\) and
\(z=1\). Its pairing with an odd character \(\chi\) is
\((1-2\chi(2))L(0,\chi)\), by the same radial limit as above.
Thus the rank is \(g\) over \(\C\), and each row has squared norm \(g\).
Since \(M=g\), the lower bound for the count becomes
\[
  g-3-\frac g2\log_p(dg)>\frac g2\log_p6-3 .
\]
For \(p\ge31\) the right side is positive since \(6^{15}>31^6\)
and \((p-1)/\log p\) increases. The smaller cases follow from
\eqref{finite}. The two middle columns in the table give the values
of \(f_j(1)\) in the indicated order of signs.
\[
\begin{array}{rrrrrr}
 p&t&j&\epsilon=1&\epsilon=-1&b_{p-j}\\ \hline
 7&2&3&6&2&6\\
 7&2&5&3&6&2\\
 13&3&3&8&6&11\\
 19&7&3&8&4&18
\end{array}
\]
Inverting \(t\) only changes the sign of the entries for \(f_j\).
When \(p=7,L=1\), \(M\mid3\) is harmless as the product in
\eqref{dilation} is empty. For \(p=7,L>1\), Lemma~\ref{values}
allows the endpoint \(5\).
\end{proof}

\section{The finite Fourier obstruction}\label{fftsec}

The following statement is independent of the functions in
\eqref{f}. We use the set \(\Rset\) exactly here.

\begin{prop}\label{obstruction}
Let \(r\in\Rset\) with \(r\ge5\). Suppose \(F,G:\Fr\to\Fp\)
are respectively odd and even and satisfy \eqref{line}.
Then \(F=0\) or \(G\) is constant.
\end{prop}

\subsection{Two multiplicative supports}
Assume \(F\ne0\) and \(G\) is nonconstant. Write
\[
 F(z)=\sum_{x\in\Fr}\wh F(x)t^{xz},\qquad
 G(z)=\sum_{x\in\Fr}\wh G(x)t^{xz}.
\]
Here \(t\) has order \(r\) in \(\Fp^\times\).
We have \(\wh F(0)=0\). On \(H=\Fr^\times\) put
\[
 \begin{aligned}
 S(x)&=t^x-t^{-x},& C(x)&=t^x+t^{-x},&
 D(x)&=\frac{t^x+1}{t^x-1},\\
 X(x)&=S(x)\wh F(x),& Y(x)&=S(x)\wh G(x),&
 D_2(x)&=D(2x).
 \end{aligned}
\]
Thus \(X\) is even, \(Y\) is odd, and both are nonzero functions.
Let \(V\perp_\times W\) mean that
\(\sum_{x\in H}V(dx)W(x)=0\) for every \(d\in H\).
Equation~\eqref{line}, with slope \(-d\), gives
\[
 \sum_{x\in H}\wh F(dx)\wh G(x)t^{udx+vx}=0.
\]
Taking sums and differences for the two signs leaves the four
multipliers
\[
              S(dx),\quad S(x),\quad S(dx)C(x),\quad C(dx)S(x).
\]
Since \(D_2=C/S\) and \(D-D_2=2/S\), we obtain
\begin{equation}\label{perps}
 X\perp_\times DY,\quad X\perp_\times D_2Y,\quad
 Y\perp_\times DX,\quad Y\perp_\times D_2X.
\end{equation}

Expand on \(H\) in multiplicative characters over
\(\ol{\Fp}\). Write \(A,B\) for the supports of the coefficients
of \(X,Y\) and write the corresponding coefficient vectors as
\(U,V\). Members of \(A\) are even characters and members of \(B\)
are odd. Put \(n=(r-1)/2\). Orthogonality means that a character
present on the first side is absent with inverse exponent on
the other. In particular
\begin{equation}\label{sizes}
                    1\le\# A,\# B\le n-2 .
\end{equation}
Indeed, if \(\#A\ge n-1\), the two nonzero functions \(DY,D_2Y\)
are supported in frequency on the same single even character.
They are nowhere zero and proportional. Yet
\[
              \frac{D_2(x)}{D(x)}
                    =\frac{t^{2x}+1}{(t^x+1)^2}
\]
takes distinct values on \(H/\{\pm1\}\), by cross multiplication.
This contradicts \(n\ge2\). Interchanging the roles gives the other bound.

For an odd character \(\gamma\), define
\(c_\gamma=\sum_{x\in H}\gamma(x)D(x)\).
Set \(W=(c_{\alpha\beta})_{\alpha\in A,\beta\in B}\).
Let \(E_A,E_B\) be diagonal with entries \(\alpha(2),\beta(2)\).
Expanding \eqref{perps} gives
\begin{equation}\label{four}
 WV=WE_B^{-1}V=0,\qquad
 U^{\mathsf T}W=(E_A^{-1}U)^{\mathsf T}W=0.
\end{equation}
The inverse appears because replacing \(D(x)\) by \(D(2x)\)
multiplies \(c_\gamma\) by \(\gamma(2)^{-1}\).
Each displayed vector has full support on its own index set.

\subsection{The two long orbits}\label{longorbit}
Suppose \(r=2q+1\) with \(q\) an odd prime and \(\ord_q p=q-1\).
Both \(A\) and \(B\) are stable under \(\gamma\mapsto\gamma^p\),
since \(X,Y\) have values in \(\Fp\). Among the even characters
there is the trivial character and one orbit of size \(q-1\).
Among the odd characters there is the quadratic character \(\lambda\)
and one orbit of the same size. By \eqref{sizes},
\(A=\{1\}\) and \(B=\{\lambda\}\).

Define \(\tau(\gamma)=\sum_{x\in H}\gamma(x)t^x\).
It is nonzero, by the Gauss sum identity for a nontrivial character,
and equals \(-1\) for the trivial character.
For \(z^r=1,\ z\ne1\), differentiation of the geometric sum gives
\(\sum_{u=1}^{r-1}u z^u=r/(z-1)\). Thus
\[
 c_\gamma=\frac{2\tau(\gamma)}{r}
                \sum_{u=1}^{r-1}u\gamma^{-1}(u).
\]
In the integers let \(B_0=\sum_{u=1}^{r-1}u\lambda(u)\) and
\(W_0=\sum_{u=1}^q\lambda(u)\).
Replacing \(u\) by the least positive residue of \(2u\) gives
\[
                  (\lambda(2)-2)B_0=rW_0 .
\]
The number \(W_0\) is odd and \(\abs{W_0}\le q<p\).
It follows that \(c_\lambda\ne0\), contradicting \eqref{four}.
This proves Proposition~\ref{obstruction} under the second condition.

\subsection{A triangular matrix over a smaller field}
It remains to handle the first condition. Keep \(r\ge5\).
Introduce the matrix on all even and odd characters given by
\begin{equation}\label{triangular}
 R_{\alpha\beta}=
 \sum_{1\le v\le u\le n}(2-[u=v])\alpha^{-1}(u)\beta^{-1}(v).
\end{equation}
This is a product of two character tables and a lower triangular
matrix with diagonal one and all entries below it equal to two.

\begin{lem}\label{rowcol}
For any \(A,B\), \(R_{A,B}\) and \(W\) differ by invertible
row and column scalings over \(\ol{\Fp}\).
\end{lem}
\begin{proof}
Use representatives \(1,\ldots,r-1\) for \(u,v\in H\).
The sum of \(\alpha^{-1}(u)\beta^{-1}(v)\) over \(u+v\ge r\)
is \(-R_{\alpha\beta}\). Indeed, replace \(v\) by \(r-v\),
then combine the terms for \(u\) and \(r-u\), using the oddness
of \(\beta\). With \([w]_r\) the representative in \([0,r-1]\), put
\[
 K_{\alpha\beta}=\sum_{u,v\in H}
             [u+v]_r\,\alpha^{-1}(u)\beta^{-1}(v).
\]
Using \([u+v]_r=u+v-r[u+v\ge r]\) gives \(K_{\alpha\beta}=rR_{\alpha\beta}\)
for \(\alpha\ne1\). For \(\alpha=1\) the sum over \(u\) is
\(r(r-1)/2-v\), and \(K_{1\beta}=-\sum_v v\beta^{-1}(v)=R_{1\beta}\).

On the other hand, expand \([w]_r\) by additive Fourier inversion.
The constant term drops out and the coefficient of \(t^{-xw}\)
is \(1/(t^x-1)\) for \(x\ne0\). The two Gauss sums give
\[
 K_{\alpha\beta}
  =-\tau(\alpha^{-1})\tau(\beta^{-1})
                  \sum_{x\in H}\frac{(\alpha\beta)(x)}{t^x-1}
  =-\tfrac12\tau(\alpha^{-1})\tau(\beta^{-1})c_{\alpha\beta}.
\]
All the factors used in the scalings are nonzero.
\end{proof}

\subsection{An integer certificate for a fixed residue order}
Write \(s=\min(\#A,\#B)\). Keep the shorter support in full and
choose any \(s\) positions from the other one. Denote the resulting
sets of even and odd characters by \(I,J\), respectively.
If \(\#A\le\#B\), then \(I=A\). Restricting the columns in
\eqref{four} to \(J\) gives
\[
 U^{\mathsf T}W_{I,J}=0,\qquad
 (E_I^{-1}U)^{\mathsf T}W_{I,J}=0.
\]
Thus \(W_{I,J}\) is singular. If \(E_I\) is nonconstant, the two
left null vectors are independent. Indeed, \(E_I^{-1}U=\lambda U\)
would force every diagonal entry of \(E_I^{-1}\) to equal
\(\lambda\), since \(U\) has no zero coordinate.
If \(\#B\le\#A\), take \(J=B\) and restrict the rows to \(I\).
Now \(V\) and \(E_J^{-1}V\) lie in the right kernel and are
independent whenever \(E_J\) is nonconstant, by the same argument.
In particular, if both diagonals are nonconstant, either choice
of shorter side gives rank at most \(s-2\). By
Lemma~\ref{rowcol} the same bounds hold for \(R_{I,J}\). Hence
its determinant vanishes, and in the rank-\(\le s-2\) case every
minor of size \(s-1\) vanishes as well.

Choose a generator \(g_0\) of \(H\) and a primitive complex
\((r-1)\)-st root \(\omega\). Lift the characters by their values
\(\omega^a\) at \(g_0\). Let \(b(I,J)\) be the absolute norm to
\(\Q\) of the determinant of the lifted submatrix in
\(\Z[\omega]\). A zero determinant has norm zero. There is a
ring map to \(\ol{\Fp}\) realizing the chosen characters since
\(p>r\). If the determinant vanishes in this field then its norm
is divisible by \(p\). Constancy of each diagonal is unchanged
under the map.

\begin{lem}\label{cert}
For \(r=5,7,11,13,17,19,23\), every pair of supports with
\(1\le\#I=\#J\le n-2\) passes the following test.
Start with \(b(I,J)\). If both diagonals are nonconstant, also
take the greatest common divisor with every
\(b(I\setminus\{i\},J\setminus\{j\})\).
The result is positive with no prime divisor greater than \(2r\).
\end{lem}

\begin{proof}
The following finite computation uses only integer arithmetic.
One simultaneous action of \((\Z/(r-1))^\times\) on the exponents
preserves all these absolute norms. The table counts every pair,
its orbits, and the orbits requiring the cofactor step.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
 \(r\)&\(g_0\)&Pairs&Orbits&Cofactor tests\\
\midrule
 5&2&0&0&0\\
 7&3&9&5&0\\
 11&2&225&59&8\\
 13&2&886&258&35\\
 17&3&12\,804&1\,708&881\\
 19&2&48\,537&8\,153&5\,464\\
 23&5&705\,309&70\,585&69\,386\\
\bottomrule
\end{tabular}
\end{center}
Here are the full loop bounds and the reductions used to check the table.
For \(s=1,\ldots,n-2\), take every \(s\)-subset \(I\) of
\(0,2,\ldots,2n-2\) and \(J\) of \(1,3,\ldots,2n-1\).
For each orbit, substitute
\(\alpha(u)^{-1}=\omega^{-a\log_{g_0}u}\) in \eqref{triangular}
and use the analogous expression for \(\beta\). Form the determinants
by expansion along the last row, starting with the empty determinant
one. To take a norm, reduce modulo \(\Phi_{2n}(X,1)\) and take
the absolute determinant of multiplication by the remainder on
the power basis. Replace a positive norm \(b\) by
\(b/\gcd(b,(2r)!)\) until this operation fixes it, leaving zero
unchanged. This commutes with the greatest common divisor.
For every orbit whose stripped determinant norm differs from one,
both diagonals have at least two values and the stripped norms
including the cofactors have greatest common divisor one.

The companion programs \texttt{minors.py} and \texttt{products.py}
reproduce the computation independently. Section~\ref{verification}
gives the size bounds justifying both integer representations.
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{obstruction}]
For the small orders, \(p\equiv1\bmod r\) and \(p\) odd give \(p>2r\).
The rank bounds force divisibility by \(p\) of the integer in
Lemma~\ref{cert}. This contradicts the lemma.
For \(r=5\) the bound \eqref{sizes} already suffices.
Together with Section~\ref{longorbit} this proves the proposition.
\end{proof}

\section{The indices and their number}\label{finalproofs}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Section~\ref{normsec} to reduce to \eqref{core}. Condition
\eqref{generator} excludes \(s\equiv1\bmod p\) for \(s\mid L\).
At \(r\ge5\) choose \(j\) by Proposition~\ref{many} and set \(k=p-j\).
Each factor in \eqref{dilation} is invertible for both weights,
so \(H_j\ne0\) and \(H_k\) is nonconstant. A failure of \eqref{goal}
implies \eqref{line}, contrary to Proposition~\ref{obstruction}.
At \(r=3\) choose \(j\) by Lemma~\ref{three}. Invertibility
at \(j\) gives \(H_j(1)\ne0\), contradicting the pairing with
\(1+\zeta\). This proves the theorem.
\end{proof}

\subsection{A single set of auxiliary classes}
For each \(r\in\Rset\) and sign choose an index \(j\) from the
set in Proposition~\ref{many} or Lemma~\ref{three} minimizing
\begin{equation}\label{loss}
                  \gcd(j,M)+\gcd(p-j,M).
\end{equation}
In a tie choose the least \(j\), and for \(p=7\) take \(j=5\).
For this choice keep just the classes \(u\in\Fp^\times\) satisfying
\begin{equation}\label{keep}
 u^{(r-1)j}\ne1,\qquad u^{(r-1)(p-j)}\ne1 .
\end{equation}
Define \(\calG_p\) as the intersection of all the resulting sets,
using the full group for the empty intersection. In particular
\(\calG_7=\{2,3,4,5\}\).
All generators belong to every set. The proof just given applies
verbatim under \eqref{keep}, since these are the two tests
\eqref{usable}. At \(p=7,L=1\) retain the separate choice \(j=3\).

The fraction deleted in a single test \eqref{keep} is exactly
\[
              \frac{\gcd(j,M)+\gcd(p-j,M)-1}{M}.
\]
Indeed \(u\mapsto u^{r-1}\) maps onto a group of order \(M\)
with equal fibers, and \(\gcd(j,p-j)=1\). Denote the positive divisor
count by \(\tau_0\). Since \(M\mid p-1\),
\[
 \sum_{j=1}^{p-1}\gcd(j,M)
     = (p-1)\sum_{d\mid M}\frac{\varphi(d)}d
     \le(p-1)\tau_0(M).
\]
There are \(\gg p/\log p\) choices in each minimization for large
\(p\), uniformly in \(r\). Hence \eqref{loss} costs at most
\(O(\tau_0(M)\log p)\). Also \(M\ge\sqrt{p-1}\), and we have
at most \(2\tau_0(p-1)\) tests. Thus
\[
    1-\delta_p\ll\frac{\tau_0(p-1)^2\log p}{\sqrt{p-1}},
\]
which implies \eqref{ratio} by the elementary divisor bound.

\subsection{Counting and independence}
The primes allowed in \(N\) form the union of \(2,p,r\) and the
primes \(s\nmid 2pr\) in the classes \(\calG_p\). For a lower bound
it suffices to count \(N=prL\), and for an upper bound it suffices
to allow any product of the allowed primes. In either case the
prime set \(\mathcal P\) is given by the same classes up to finitely
many changes. We record the elementary counting argument.

Write \(b(m)\) for the indicator that all prime divisors of \(m\)
belong to \(\mathcal P\). By Mertens' theorem in progressions
\cite{will},
\[
  \sum_{m\le x}\frac{b(m)}m
       \le\prod_{\substack{l\le x\\l\in\mathcal P}}(1-1/l)^{-1}
       \asymp_{p,\mathcal P}(\log x)^{\delta_p}.
\]
The prime number theorem, or Chebyshev's upper bound, gives
\begin{align*}
 \sum_{m\le x} b(m)\log m
 &=\sum_{d\le x} b(d)
   \sum_{\substack{l^a\le x/d\\ l\in\mathcal P,\ a\ge1}}\log l
 \ll x\sum_{d\le x}\frac{b(d)}d .
\end{align*}
Split off \(m\le\sqrt x\) to obtain the upper bound in \eqref{count}.

For the reverse bound put \(y=x^\theta\) with a small fixed
\(\theta>0\). Give the squarefree products \(d\) of primes in
\(\mathcal P\) up to \(y\) weight \(1/d\). The total weight is
\(\prod_{l\le y,\,l\in\mathcal P}(1+1/l)\asymp(\log x)^{\delta_p}\).
The weighted mean of \(\log d\) is
\(\sum_{l\le y,\,l\in\mathcal P}(\log l)/(l+1)\ll\log y\).
Take \(\theta\) sufficiently small that at least half the weight
lies on \(d\le x^{1/3}\). For each such \(d\), the prime number
theorem in progressions gives \(\gg_{p,\mathcal P}x/(d\log x)\)
primes \(l\in\mathcal P\) in \((x/(2d),x/d]\), uniformly for
large \(x\). In \(dl\) the prime \(l\) is uniquely determined as
its largest prime factor. Summing gives the lower bound for the
products, and replacing \(x\) by \(x/(pr)\) gives that for the indices.

Finally, in a finite linear relation of classes take the largest
index with nonzero coefficient. A prime from \eqref{goal} at this
index divides none of the preceding differences. Its valuation
modulo \(p\) contradicts the relation. The identical argument for
the cyclotomic values proves the second independence statement.
This finishes the proof of Theorem~\ref{density}.

\begin{cor}\label{power}
For every \(\ord_p(b/a)=r\) and squarefree odd \(L\) covered by
either theorem,
\[
             \frac{\Phi_{rpL}(a,b)}{p^{[L=1]}}\notin\Z^p,\qquad
             \Phi_{2rpL}(a,b)\notin\Z^p .
\]
\end{cor}
\begin{proof}
At \(L=1\) the sole nonprimitive factor is the single \(p\)
in the odd index, as computed in Section~\ref{normsec}. For \(L>1\),
the order at \(p\) excludes \(p\) in both values. In every case
a primitive valuation from \eqref{goal} survives.
\end{proof}

\subsection{A short criterion valid at every odd prime order}
There is also a scalar test that does not need a restriction on \(r\)
from Proposition~\ref{obstruction}. Define the Bernoulli numbers by
\(T/(\exp T-1)=\sum B_i T^i/i!\).

\begin{prop}\label{scalar}
Let \(p\ge7\) be prime and \(r\) any odd prime dividing \(p-1\).
Suppose \(p\) does not divide the numerator of \(B_{p-3}\).
Under the base and index conditions of Theorem~\ref{main},
replace \eqref{generator} by the following condition. For each
prime \(s\mid L\) require
\[
        s\equiv \sigma_s\bmod r,\qquad
        \sigma_s\in\{1,-1\},\qquad
        (\sigma_s s)^3\not\equiv1\bmod p.
\]
Then \eqref{goal} holds.
\end{prop}
\begin{proof}
The hypotheses exclude \(s\equiv1\bmod {rp}\). Reduce to \eqref{core}.
Use weight \(3\) on \(A_1\)
and \(p-3\) on \(1+\zeta\). For \(w=\epsilon t\),
\[
 f_3(1)=-\frac{w(1+w)}{(1-w)^3}\ne0,\qquad
 b_{p-3}=(2^{p-3}-1)\frac{B_{p-3}}{p-3}\ne0\pmod p.
\]
The second identity follows by subtracting the two regularized
series for \(\exp(2T)-1\) and \(\exp T-1\).
On odd functions each \(D_s\) acts by \(\sigma_s\), so
\(H_3(1)=f_3(1)\prod_{s\mid L,\ s\ {\rm prime}}(\sigma_s s^3-1)\)
is nonzero. The required pairing would give \(H_3(1)b_{p-3}=0\).
\end{proof}

\section{Independent radicals at every level}\label{rootssec}

In the complex setting, compatible roots give coordinates for
separating points on a tower \cite{H86}. Observations on its
sheets lead to finite descent questions \cite{H90}, and the
factorization of polynomials over function fields can stabilize at
a finite level \cite{H98}. Here we study a different arithmetic
question. When can all the radical coordinates of a finite list of
integers be rotated independently by field automorphisms?
We use the standard Kummer pairing \cite[pp.~75--76]{ft} and
give the argument for these particular fields.

Fix the same \(p,a,b\) and take \(N_1<\cdots<N_k\) for which
\eqref{goal} holds with \(p\mid N_i\) for each \(i\).
Use either of the two lists
\[
      D_i=a^{N_i}-b^{N_i}\quad(1\le i\le k),
 \qquad\text{or}\qquad
      D_i=\Phi_{N_i}(a,b)\quad(1\le i\le k).
\]
The results apply separately to each list. Choose compatible
primitive roots of unity \(\zeta_{p^t}\) and radicals \(\alpha_{i,t}\)
in one algebraic closure of \(\Q\), so that
\[
 \alpha_{i,t}^{p^t}=D_i,\qquad
 \alpha_{i,t+1}^{p}=\alpha_{i,t},\qquad
 \zeta_{p^{t+1}}^p=\zeta_{p^t}.
\]
Put \(F_t=\Q(\zeta_{p^t})\), \(F_\infty=\bigcup_{t\ge1}F_t\)
and \(E_t=F_t(\alpha_{1,t},\ldots,\alpha_{k,t})\).

\begin{thm}[Degree at each level]\label{kummerfinite}
For \(t\ge1\) put \(m=p^t\). Then
\[
     [E_t:F_t]=p^{tk},\qquad
     \Gal(E_t/F_t)\simeq(\Z/m\Z)^k .
\]
The group acts by all independent multiplications of the
\(\alpha_{i,t}\) by \(m\)th roots of unity. The same degree and
group hold for \(F_sE_t/F_s\) whenever \(s\ge t\).
\end{thm}

\begin{proof}
For each \(i\) choose a primitive prime \(\ell_i\) as in
\eqref{goal}. We have \(N_i\mid\ell_i-1\), so \(\ell_i\ne p\).
For \(j<i\), the prime \(\ell_i\) divides neither the earlier
difference nor its cyclotomic factor. At \(j=i\) the two valuations
coincide, since the other cyclotomic factors divide differences
of smaller index. Thus
\[
              V=(v_{\ell_i}(D_j))_{1\le i,j\le k}
\]
is upper triangular with diagonal entries prime to \(p\).

Fix \(s\ge t\). Every \(\ell_i\) is unramified in \(F_s\), since
only \(p\) can ramify in this cyclotomic field \cite{wash}.
The normalized valuation at any prime above \(\ell_i\) therefore
restricts to \(v_{\ell_i}\). If \(\prod_jD_j^{u_j}\) is an
\(m\)th power in \(F_s\), these valuations yield \(Vu=0\bmod m\).
The diagonal entries are units modulo \(m\), whence \(u=0\bmod m\).

The field \(F_sE_t\) is the splitting field over \(F_s\) of
the polynomials \(X^m-D_i\). Write
\(\sigma(\alpha_{i,t})/\alpha_{i,t}=\zeta_m^{c_i(\sigma)}\).
As \(\sigma\) fixes \(\zeta_m\), the map \(\sigma\mapsto(c_i(\sigma))_i\)
is an injective homomorphism into \((\Z/m\Z)^k\).
If its image were proper, the nonzero quotient would admit a
surjection onto \(\Z/p\Z\). Composing with the inclusion of this
group into \(\Z/m\Z\) sending \(1\) to \(m/p\) gives a nonzero
linear form \(c\mapsto\sum_i u_i c_i\) vanishing on the image.
For integer representatives of the \(u_i\), the product
\(\prod_i\alpha_{i,t}^{u_i}\) would belong to \(F_s\). Raising to
the power \(m\) contradicts the valuation calculation. This proves
surjectivity and hence the degree formula, including the case \(s=t\).
\end{proof}

\begin{cor}[The compatible tower]\label{kummerinfinite}
For \(E_\infty=\bigcup_{t\ge1}E_t\), there is a topological
isomorphism \(\Gal(E_\infty/F_\infty)\simeq\Z_p^k\), where
\(\Z_p\) denotes the ring of \(p\)-adic integers.
\end{cor}
\begin{proof}
Fix \(t\). A relation \(\prod_iD_i^{u_i}=z^{p^t}\) with
\(z\in F_\infty\) already holds in some \(F_s\), \(s\ge t\).
The preceding proof forces \(p^t\mid u_i\) for all \(i\). The
same homomorphism argument over \(F_\infty\) thus gives
\(\Gal(F_\infty E_t/F_\infty)=(\Z/p^t\Z)^k\) in the chosen coordinates.
Taking \(p\)th powers of the radical and root-of-unity coordinates
shows that restriction from level \(t+1\) reduces each exponent
modulo \(p^t\). These finite Galois extensions are nested and
their union is \(E_\infty\). Compatible finite automorphisms define
a unique automorphism on that union. Taking the inverse limit gives
the asserted isomorphism with the profinite topology.
\end{proof}

\section{Verification and a limitation of the line test}\label{verification}

\subsection{Two ways to compute the norms}
Both programs in Lemma~\ref{cert} take norms in the character field
\(\Q(\omega)\), where \(\omega\) has order \(2n=r-1\).
They use no floating-point rank decisions.
Write \(P(X)=\Phi_{2n}(X,1)\), \(d_0=\varphi(2n)\).

In \texttt{minors.py}, put \(B=n!n^{2n}\) and \(b=8B+1\).
The absolute sum of the coefficients of each entry
in \eqref{triangular} before reduction is at most \(n^2\).
For the orders in the table, all coefficients of \(X^i\bmod P\)
for \(0\le i<2n\) are \(0,\pm1\), checked by successive multiplication
by \(X\). Thus each reduced coefficient of each minor is bounded by
\(B\). Compute determinants with \(X=b\bmod P(b)\).
The remainder polynomial evaluated at \(b\) has absolute value
at most \(B(b^{d_0}-1)/(b-1)<b^{d_0}/8\), while
\(P(b)>b^{d_0}/2\). Centered residues and balanced base-\(b\) digits
therefore recover the coefficients exactly. The final determinant
of the integer multiplication matrix uses fraction-free elimination.

In \texttt{products.py}, choose the largest generator in place of
the smallest, use the full triangle \(u+v\ge r\), and expand along
the first column. This computes the negative conjugate matrix.
Each entry at any complex embedding has modulus at most \(rn\).
Put \(B'=n!(rn)^n\), \(b'=4B'+3\). Multiply the residues of a
minor over all simultaneous unit multiples of the exponents modulo
\(2n\), computing in \(\Z/P(b')\Z\) with \(X=b'\).
This gives the norm up to sign, because sorting the permuted indices
can change the signs of the determinants.
The norm has modulus at most \((B')^{d_0}\), whereas
\[
              P(b')\ge(b'-1)^{d_0}>2(B')^{d_0}.
\]
The smaller of the two absolute representatives thus gives the exact
absolute norm. Both calculations give the table in Lemma~\ref{cert}.

\subsection{Why the finite test needs a hypothesis}
The line equations alone admit nontrivial pairs for some larger
orders. Here is a reproducible example over \(\mathbf F_{1753}\).
Take \(r=73,\ t=1006\). On \(H=\mathbf F_{73}^\times\) set
\(\chi(5)=480\), which defines a character of order \(24\). With
\(c_i=c_{\chi^i}\) the four values are
\[
 (c_1,c_7,c_{13},c_{19})=(340,1043,1584,1745),
                  \qquad c_1 c_{19}=c_7 c_{13}.
\]
Set
\[
 X=c_7\chi^2-c_1\chi^8,\qquad
 Y=c_{13}\chi^{-1}-c_1\chi^{11}.
\]
Then \(\chi^6(2)=\chi^{12}(2)=1\), so the two diagonal actions
in \eqref{four} are scalar on these supports. The four values of
\(c_i\) give both kernels in \eqref{four}. Set
\(\wh F=X/S\), \(\wh G=Y/S\) off zero and both transforms equal
to zero at zero. Inverting gives a nonzero odd \(F\) and a
nonconstant even \(G\). They satisfy \eqref{line}: the four
multipliers giving \eqref{perps} account for every odd term in
\(t^{udx+vx}\), and the even terms vanish by parity.
The program \texttt{fourier.py} also verifies the \(648\) sums
directly. These functions are abstract Fourier data. Whether the
arithmetic functions \eqref{dilation} can satisfy all the required
equations beyond the proved ranges is a separate question.

\subsection{Other checks}
The local series and the short rows are checked on small inputs
in \texttt{local.py} and \texttt{weights.py}. Two further programs,
\texttt{fourier.py} and \texttt{lift.py}, check the character
scalings and the changes of index. The finite computation used in the proof
is the support test in Lemma~\ref{cert}. The other computations
illustrate the identities and check sensitive cases, including the
possible change of the last coordinate at a pole.

The additional program \texttt{check\_examples.py} verifies the
orders and valuations of the opening examples. It also checks the
action of the displayed valuation matrix on pairs of residues for
\(m=7,49,343\). The field degree and the infinite tower follow
from the proofs in Section~\ref{rootssec}. Reproduction instructions
and all seven output logs accompany the source in \texttt{anc/}.

\section*{Contributions and AI assistance}
Rui Hao directed the research program and selected the problems concerning first occurrence and multiplicity.

ChatGPT and Codex assisted with the mathematical arguments, the root tower application, literature review, the design and execution of the verification programs, and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}